\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Yan Pei},pdftitle={The sharp asymptotic constant for randomized ordinal voting with unit-sum utilities}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newcommand{\G}{\mathcal G}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{D_m^\star}
\newcommand{\W}{W_u}
\newcommand{\R}{\mathbb R}
\begin{document}
\begin{center}
{\LARGE\bfseries The sharp asymptotic constant for randomized\\[4pt] ordinal voting with unit-sum utilities\par}
\vspace{12pt}
{\large Yan Pei}\quad $\cdot$ \quad December 30, 2026
\end{center}
\begin{abstract}
A voting rule observes complete rankings and chooses a lottery over $m$ candidates. Each voter has nonnegative utilities summing to one. Allowing any finite electorate, we show that the optimal worst-case ratio of maximum welfare to expected welfare is $\sqrt{2\mathcal G m}+O(1)$, where $\mathcal G$ is the Euler--Gompertz constant. The upper bound follows from a quadratic inequality for the welfare of a lottery induced by an adversary. Its minimizing vector determines the sizes of candidate groups in a matching lower bound. A tridiagonal representation identifies the constant and controls truncation. The result also holds for strictly positive utilities inducing strict rankings.
\end{abstract}
\section{How much welfare can rankings guarantee?}
Two voters who agree on a ranking may disagree sharply about how much is at stake. One may care only about her favorite, while the other values almost every candidate equally. A lottery hedges against this ambiguity. How efficient can the best such hedge be?

Write $A$ for the $m$ candidates and $\sigma$ for a profile of $n$ strict rankings. Voter $i$ has $u_i\in\Delta(A)$ weakly decreasing along her ranking. Write $u\sim\sigma$ for this restriction. For a lottery $p$, put $\W(p)=n^{-1}\sum_i\sum_a p_a u_i(a)$ and write $\W(a)$ for a pure choice. Define
\[
\D=\sup_{n\ge1,\,\sigma}\ \min_{p\in\Delta(A)}\
\sup_{u\sim\sigma}\frac{\max_{a\in A}\W(a)}{\W(p)}.
\]
A zero denominator gives infinite distortion. The lottery can be chosen separately for each profile. No incentive constraint is imposed.

Boutilier et al.~\cite{B} studied optimal lotteries and established a square-root lower bound. Ebadian et al.~\cite[Theorem 3.4]{E} gave a matching order upper bound even for balanced utilities. We focus on the leading coefficient under unit-sum normalization.
\begin{thm}\label{main}
Let $\G=\int_0^\infty e^{-x}/(1+x)\,dx$. For every $m\ge1$,
$\D\le\sqrt{2\G m}$. As $m\to\infty$,
\[
\sqrt{2\G m}-3-o(1)\ \le\ \D\ \le\ \sqrt{2\G m}.
\]
In particular $\D/\sqrt m\to\sqrt{2\G}=1.092105638\ldots$.
\end{thm}
The additive bound does not identify a second-order constant. The lower bound uses electorates whose size may grow with $m$.

\newpage
\section{A quadratic cost of concentrating welfare}
For $y\in\R_+^L$ let $T_j=\sum_{r=j}^L y_r$ and $T_{L+1}=0$. Define
\begin{equation}\label{q}
 Q_L(y)=\sum_{r=1}^L y_r\sum_{j=1}^r j y_j
 =\sum_{j=1}^L j y_j T_j,\qquad c_L=\min_{y\in\Delta_L}Q_L(y),
\end{equation}
where $\Delta_L$ is the probability simplex on $L$ ranks. The inner sum will measure how much probability must lie above a target in a ranking.
\begin{lem}\label{matrix}
The minimizer is unique and strictly positive. It satisfies $B:=\sum_j j y_j=\sum_jT_j\le 2c_L$. Moreover $1/2\le c_L\le1$ and
\[
0\le \G-\frac1{2c_L}\le L\left(e^{-\sqrt L/2}+e^{-\sqrt L}\right).
\]
\end{lem}
\begin{proof}
Using $2y_jT_j=T_j^2-T_{j+1}^2+y_j^2$ gives
\[
2Q_L=\sum_{j=1}^L T_j^2+\sum_{j=1}^L j(T_j-T_{j+1})^2=T^\top H_LT,
\]
where $H_L$ has diagonal $2j$ and adjacent entries $-j$ between $j$ and $j+1$. Thus $H_L\succeq I$. The bounds on $c_L$ follow from $T_1=1$ and testing $y=e_1$.

Put $v=H_L^{-1}e_1$. Then $v_1>0$. Setting $v_{L+1}=0$, the last $L-1$ equations give
$(j-1)(v_{j-1}-v_j)=v_j+j(v_j-v_{j+1})$ for $j\ge2$.
Starting at $v_L$, a nonpositive value would force $v_1\le0$ by backward induction. Hence $v_1>\cdots>v_L>0$ for $L>1$. Minimizing the positive definite form with $T_1=1$ gives $T=v/v_1$, which is feasible, and $2c_L=1/v_1$. At this interior simplex minimum all partial derivatives in $y$ equal $2c_L$ by homogeneity. The last derivative is $B+Ly_L$.

For a direct evaluation, set $h_j=\int_0^\infty e^{-x}x^j/(1+x)^{j+1}\,dx$ for $j\ge0$. Integrate the derivative of $e^{-x}(x/(1+x))^j$ on the positive half-line. The boundary term gives $2h_0-h_1=1$, and for $j\ge1$,
\[
-jh_{j-1}+2(j+1)h_j-(j+1)h_{j+1}=0.
\]
Thus $H_L(h_0,\ldots,h_{L-1})^\top=e_1+Lh_Le_L$. By symmetry and $\|H_L^{-1}\|_2\le1$, we have $0\le h_0-v_1=Lh_Lv_L\le Lh_L$. Split the integral at $\sqrt L$. Below the split, $(x/(1+x))^L\le e^{-L/(1+\sqrt L)}$, and above it the integral is at most $e^{-\sqrt L}$. Since $h_0=\G$, this proves the claim.
\end{proof}
This gives a direct derivation of the constant. Eliminating the last coordinate successively also yields the classical continued fraction for $\G$ recorded in \cite{G}.

\newpage
\section{A universal guarantee from the adversary's lottery}
Fix $\sigma$ and set $\alpha=\sqrt{c_m/m}$. We seek a lottery satisfying
\begin{equation}\label{guar}
\W(p)-\alpha\W(a)\ge0\qquad\text{for every }u\sim\sigma,\ a\in A.
\end{equation}
This difference is the payoff in a zero-sum game. The rule chooses a candidate and the adversary chooses utilities and a target $a$. Mixed play by the rule gives $p$.

To see why a finite game suffices, list one voter's utilities in rank order as $w_1,\ldots,w_m$ and put $w_{m+1}=0$. The vector is a mixture of the uniform distributions on the first $k$ ranks with coefficients $k(w_k-w_{k+1})$. These are nonnegative, sum to one, and recover each coordinate by telescoping. Taking products across voters and using linearity, it suffices to allow pure adversarial actions consisting of a target and one prefix length per voter.

Fix any distribution on these actions. Write $X$ for the random target, $q_a=\Pr(X=a)$ for its marginal, and $W=\E[\W(X)]$. We may respond to this distribution by playing $q$ independently of the realized action. For voter $i$ with ranking $a_1,\ldots,a_m$, define
\[
y_{i,r}=\E[\mathbf 1_{\{X=a_r\}}u_i(a_r)].
\]
The first $r$ utilities each exceed or equal $u_i(a_r)$, so $u_i(a_r)\le1/r$ and $q_{a_r}\ge r y_{i,r}$. Conditional on the target rank, the lottery's mass on all candidates at least as highly ranked earns at least the target utility per unit of mass. Consequently
\begin{align*}
\E\left[\sum_a q_a u_i(a)\right]
&\ge \sum_r y_{i,r}\sum_{j\le r}q_{a_j}\\
&\ge Q_m(y_i)\ge c_m\left(\sum_r y_{i,r}\right)^2 .
\end{align*}
The last inequality uses homogeneity, including the zero vector. Averaging and applying Jensen's inequality yields $\E[\W(q)]\ge c_m W^2$.

The uniform lottery always earns $1/m$. The better of these two responses therefore earns at least
\[
\max\{1/m,c_m W^2\}\ge\sqrt{c_m/m}\,W.
\]
Every mixed adversary admits a response with nonnegative expected payoff. Finite minimax now gives one lottery satisfying \eqref{guar} simultaneously against all actions. This last step removes dependence on the adversary. It follows from Lemma~\ref{matrix} that
\[
\D\le\sqrt{m/c_m}\le\sqrt{2\G m}.
\]
The lower bound will place the target among the leading ranks of some voters and make the remaining voters nearly indifferent across many candidates.

\newpage
\section{A common ranking profile for many hidden targets}
Fix $L$ and take the minimizing vector from Lemma~\ref{matrix}. Write $c=c_L$ and choose $s>0$ solving $cs^2+Bs=m$. For each rank $j\le L$, form a disjoint group $G_j$ with
\[
 k_j=1+\lceil sT_j\rceil,\qquad K=\sum_jk_j,\qquad M=m-K+L.
\]
Assume $K\le m$, as verified below for our choice of $L$. The other $m-K$ candidates are called ordinary. Take one voter for every tuple in $\prod_j G_j$. Each voter ranks her tuple first, in group order, then all ordinary candidates, then the remaining group members. Fix any order within the last two blocks.

Choose a target $X$ with probability $r y_r/Z$ \emph{per member} of $G_r$, where $Z=\sum_r k_r r y_r$. If $X$ occurs at rank $r$ of a voter's tuple, give her uniform utility on the first $r$ ranks. Otherwise give her uniform utility on the first $M$ ranks. Both profiles of individual utility respect the same ranking. In the latter case the target lies below rank $M$.

For $X\in G_r$, precisely $1/k_r$ of voters have $X$ in their tuple. Hence
\[
 \W(X)=1/(rk_r),\qquad \E[\W(X)]=\sum_r k_r\frac{r y_r}{Z}\frac1{rk_r}=\frac1Z .
\]
For each voter the probability of a target in her tuple is $B/Z$. An ordinary candidate therefore has expected welfare $d=(Z-B)/(ZM)$. A fixed member $b\in G_j$ earns positive utility only from the fraction $1/k_j$ of voters whose tuple contains it. For each such voter, targets in her tuple at ranks $r\ge j$ contribute $\sum_{r\ge j}(r y_r/Z)/r=T_j/Z$. Thus
\[
 \E[\W(b)]=\frac{1}{k_j}\left(\frac{T_j}{Z}+d\right).
\]
By \eqref{q} and rounding,
\[
 sc\le Z-B\le sc+B,\qquad cs^2-L\le M\le cs^2.
\]
It follows that $MT_j/(Z-B)\le sT_j\le k_j-1$. Every fixed candidate earns at most $d$ in expectation. So does any lottery chosen from the common profile. Comparing expectations, some realization has $\W(p)\le Zd\,\W(X)$. The best candidate is at least as good as $X$, proving
\begin{equation}\label{lb}
\D\ge\frac{M}{Z-B}\ge\frac{cs^2-L}{cs+B}
\ge s-\frac Bc-\frac{L}{cs+B}.
\end{equation}
Take $L=\lfloor m^{1/3}\rfloor$. Then $K\le sB+2L=O(\sqrt m)$ and $s=\Theta(\sqrt m)$. The quadratic formula gives $s\ge\sqrt{m/c}-B/(2c)$. Lemma~\ref{matrix} gives $B/c\le2$ and $\sqrt{m/c}=\sqrt{2\G m}+o(1)$. Inserting these estimates in \eqref{lb} proves Theorem~\ref{main}.

\newpage
\section{Strict preferences and computation}
\paragraph{Strictly positive, strictly ordered utilities.}
For rank $j$ put $w_j=2(m-j+1)/(m(m+1))$. Replace each voter's utility in rank order by $(1-\varepsilon)u_i+\varepsilon w$ for $0<\varepsilon<1$. This preserves normalization and makes every comparison strict. For fixed rankings and a fixed lottery, each welfare difference in \eqref{guar} is continuous in utilities. Any guarantee on this dense subclass therefore extends to all weakly consistent utilities. This proves equality of the two optimal distortions without dividing by a possibly vanishing welfare.

\paragraph{Computing the lottery.}
Instance-optimal lotteries via linear programming are known \cite{B,E}. For clarity we give the prefix formulation corresponding to our proof. Write $S_{ik}$ for voter $i$'s first $k$ candidates. Maximize $t\ge0$ over $p\in\Delta(A)$ and unrestricted real $z_{ia}$ subject to
\[
 k z_{ia}\le\sum_{b\in S_{ik}}p_b-t\mathbf1_{\{a\in S_{ik}\}}
 \quad(i,a,k),\qquad \sum_i z_{ia}\ge0\quad(a\in A).
\]
For fixed $p,t,a$, the largest feasible individual bounds are the minima of the prefix differences divided by $k$. Voters may realize these minima independently. Thus the sum condition is exactly the welfare guarantee for target $a$. The reciprocal of the optimum is the profile's minimum distortion. There are $nm+m+1$ variables and $nm^2+m$ displayed inequalities.

\paragraph{Scope.}
The adversarial construction exploits a specific feature of unit-sum utilities. Putting mass on a target at rank $r$ costs at least $r$ times its utility. The same factor determines the target probabilities in the lower bound. Other normalizations need separate analysis. Whether the additive gap from $\sqrt{2\G m}$ converges remains open in this analysis.

\paragraph{Methodology and contributions.}
Yan Pei selected the research question and directed the investigation. OpenAI ChatGPT and Codex generated the mathematical arguments, including the upper bound, the grouped construction and the constant evaluation, drafted the manuscript, searched for references and produced numerical checks. These checks are supplementary. The arguments here are mathematical proofs without formal proof-assistant verification.

\end{document}